\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=28mm,bottom=28mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage{microtype,graphicx,xcolor,tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{143B57}
\definecolor{sea}{HTML}{08746E}
\definecolor{slate}{HTML}{526270}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={Exponential lower bounds on approximate stabilizer rank from planar tensor stability},
 pdfauthor={Farrokh Labib},
 pdfsubject={Conditional exponential lower bounds for T and CCZ states}}
\title{Exponential lower bounds on approximate stabilizer rank\\[2pt]
from planar tensor stability}
\author{Farrokh Labib\\[3pt]
  \normalsize Unitary Foundation\\
  \small\href{mailto:farrokh@unitary.foundation}{\texttt{farrokh@unitary.foundation}}}
\date{13 December 2026}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\F}{\mathbb F_2}
\newcommand{\C}{\mathbb C}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\CCZ}{\mathrm{CCZ}}
\newcommand{\cS}{\mathcal S}

\newcommand{\hU}{\widehat U}
\newcommand{\hV}{\widehat V}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\fnorm}[1]{\norm{#1}_{\mathrm F}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\transpose}{\mathsf T}

\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\maketitle
\begin{abstract}
We show that a planar tensor inequality from \emph{Arithmetic tensor geometry}
implies an exponential lower bound on the approximate stabilizer rank of
$\ket T^{\otimes m}$ at Euclidean error $2^{-m/6}$, with base-two exponent at
least $1/448$. The main step converts a stabilizer approximation of a tensor
power of the CCZ state into an approximation of two crossing identity wires.
For these wires the geometric error term in the planar inequality vanishes.
Combined with Yuchen Liu's rank-preserving error reduction, the result gives
an exponential lower bound at every fixed error below one. We also give a
direct argument for superpolynomial growth at every fixed error below $1/\sqrt2$.
\end{abstract}

\noindent\textbf{AI disclosure.}
The author proposed applying the December 2026 tensor geometry results to
approximate stabilizer rank and pointed out the error reduction in~\cite{Liu}.
Starting from the partial-swap construction in~\cite{PS}, Codex (GPT-6)
derived the reduction to crossing identity wires and the resulting rank
bounds. It also simplified the circuit, performed small numerical checks,
reviewed the literature and drafted the manuscript.

\section{Introduction}

A classical simulation of a Clifford+$T$ circuit can replace its $m$ non-Clifford
gates by a supply of $m$ copies of the magic state
$\ket T=(\ket0+e^{i\pi/4}\ket1)/\sqrt2$. The cost of simulating the resulting
stabilizer operations depends on how economically one can express
$\ket T^{\otimes m}$ as a linear combination of stabilizer states
\cite{BSS,BG}. How much can one save by allowing a small error?

Bravyi, Smith and Smolin \cite{BSS} proved an $\Omega(\sqrt m)$ lower bound
on the exact stabilizer rank of $\ket T^{\otimes m}$. Peleg, Shpilka and
Volk \cite{PSV} improved this to $\Omega(m)$. A linear bound for analogous
magic states in every prime dimension follows from higher-order Fourier
analysis \cite{Lab}. For approximate decompositions, Mehraban and Tahmasbi
\cite{MT} obtained a nearly quadratic lower bound at fixed error. Sinha and
Lovitz \cite[Corollary 6.4]{SL} proved a bound of order $m^2/\log m$ for
tensor powers of any fixed pure non-stabilizer qubit state.

More recently, Yinchen Liu and Huanyi Zhou \cite[Theorem 1]{LZ} used the
planar spectral functionals of \cite{EG} to obtain the exact lower bound
$2^{m/384}$. With additional results on semidirect sums of tensors and
rectangular matrix multiplication exponents, they obtained a bound
exceeding $2^{m/16}$ for products
of arbitrary pure non-stabilizer qubits \cite[Appendix A]{LZ}.
An exact bound excludes membership in a small stabilizer span but gives
no quantitative estimate of the distance to that span.

We address this distance question using the approximation theorem of
\emph{Arithmetic tensor geometry} \cite[Theorem 8.1]{ATG}. It applies to
products of shared indices. Our main observation is that two copies of a
suitable approximation, together with a sum of explicitly known permutations,
can approximate just such a product. Yuchen Liu's error-reduction theorem
\cite{Liu} then relates the precision required by this construction to
fixed error on a larger register. We state both preprint inputs explicitly
and take them as hypotheses.

\subsection{Main results}
For a unit vector $\psi$ on $n$ qubits, write
\[
 \chi_\delta(\psi)=
 \min\left\{R:\ \left\|\psi-\sum_{i=1}^{R}\alpha_i s_i\right\|_2\le\delta,\
       \alpha_i\in\C,\ s_i\text{ an }n\text{-qubit stabilizer state}\right\}.
\]
A stabilizer state is a Clifford image of $\ket{0}^{\otimes n}$. The approximating
vector may have arbitrary norm. The exact stabilizer rank is $\chi_0(\psi)$.
Put $\zeta=e^{i\pi/4}$, $\ket{+}=(\ket0+\ket1)/\sqrt2$ and
\[
 t_m=\left(\frac{\ket0+\zeta\ket1}{\sqrt2}\right)^{\otimes m},
 \qquad c_k=(\CCZ\ket{+++})^{\otimes k},
 \qquad \CCZ\ket{abc}=(-1)^{abc}\ket{abc}.
\]
Logarithms are binary unless written $\ln$.

\begin{theorem}\label{thm:main}
Assume the planar inequality in Hypothesis~\ref{hyp:plane}. For any
nonnegative error sequences $\eps_k=o(2^{-k}/k)$ and
$\delta_m=o(2^{-m/7}/m)$,
\begin{equation}\label{eq:rates}
 \liminf_{k\to\infty}\frac{\log\chi_{\eps_k}(c_k)}{k}\ge\frac1{64},
 \qquad
 \liminf_{m\to\infty}\frac{\log\chi_{\delta_m}(t_m)}{m}\ge\frac1{448}.
\end{equation}
In particular, the second estimate holds at errors $2^{-m/6}$, $2^{-m}$
and $2^{-m^2}$.
\end{theorem}

\begin{corollary}\label{cor:fixed}
Under the same hypothesis, $\chi_\delta(t_m)$ eventually exceeds every polynomial
for each fixed $0\le\delta<1/\sqrt2$. Assuming also the transfer inequality
\eqref{eq:liu}, $\liminf_{m\to\infty}m^{-1}\log\chi_\delta(t_m)>0$ for every fixed
$0\le\delta<1$.
\end{corollary}

\subsection{Proof idea}
A spectral functional is invariant under multiplication by a nonzero
scalar. Consequently, a residual vector of arbitrarily small norm can
have large spectral value. We avoid estimating the functional on this
residual by changing the target of the approximation.

The partial swaps of two registers commute and are diagonal in a common
Bell basis. An earlier construction for exact rank~\cite{PS} selects a
small simultaneous eigenspace and represents its projector as $UU^\transpose$.
Solving the character formula for the identity gives
\[
 I=2^r UU^\transpose-\sum_{d\ne0}\sigma(d)S_d ,
\]
where the $S_d$ swap selected qubit pairs. We approximate $U$ by projecting
a CCZ approximation and compressing its Bell labels. We keep every $S_d$
exact. With a suitable planar placement the nonidentity swaps have small
total spectral contribution, while the reconstructed tensor is close to
the identity in Frobenius norm. The planar stability inequality therefore
forces a large contribution from the two copies of the approximated $U$.
The tripartite stabilizer normal form turns this into a rank lower bound.

\section{A stability inequality on five sites}\label{sec:plane}
Place $A=(3/5,4/5)$, $B=(-3/5,4/5)$, $A'=-A$, $B'=-B$ and $O=(0,0)$.
Write $S=\{A,B,A',B'\}$. For a set $I$ of at least two of these sites, let
$W(I)$ be half the perimeter of its convex hull, with the length convention for
a segment. The triangles $ABO$ and $A'B'O$ have width $8/5$, and $W(S)=14/5$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.27cm,y=1.27cm,site/.style={circle,fill=ink,inner sep=1.65pt},
 wire/.style={line width=1.4pt,line cap=round}]
\foreach \x/\j in {0/1,3.55/2,7.1/3}{
 \begin{scope}[xshift={\x*1.27cm}]
 \coordinate (A) at (.6,.8); \coordinate (B) at (-.6,.8);
 \coordinate (Ap) at (-.6,-.8); \coordinate (Bp) at (.6,-.8);
 \coordinate (O) at (0,0);
 \draw[slate!45,thin] (B) rectangle (Bp);
 \ifnum\j=1
   \draw[wire,sea] (B)--(Bp);
   \draw[wire,ink,preaction={draw=white,line width=4pt}] (A)--(Ap);
   \node[font=\small] at (0,-1.55) {Identity \quad $4$};
 \fi
 \ifnum\j=2
   \draw[wire,ink] (A)--(Bp); \draw[wire,sea] (B)--(Ap);
   \node[font=\small] at (0,-1.55) {Swap \quad $16/5$};
 \fi
 \ifnum\j=3
   \filldraw[fill=sea!10,draw=sea,thick] (B)--(A)--(O)--cycle;
   \filldraw[fill=ink!10,draw=ink,thick] (Ap)--(Bp)--(O)--cycle;
   \node[site,label=right:{$O$}] at (O) {};
   \node[font=\small] at (0,-1.55) {Contraction at $O$};
 \fi
 \node[site,label=above:$A$] at (A) {};
 \node[site,label=above:$B$] at (B) {};
 \node[site,label=below:$A'$] at (Ap) {};
 \node[site,label=below:$B'$] at (Bp) {};
 \end{scope}}
\end{tikzpicture}
\caption{The two wires for a single coordinate. Swapping the outputs saves $4/5$
in total length. The crossing on the left has no tensor at its intersection.
On the right the two label registers meet at a genuine fifth site.}
\label{fig:geometry}
\end{figure}

\paragraph{Compatible systems.}
A tensor on $I$ has one finite-dimensional complex vector space per site.
Products group factors at equal sites. A system assigns each $I$ a nonnegative
functional $F_I$, normalized to one on nonzero simple tensors and zero on zero.
It is monotone under local linear maps, multiplicative on products and additive
on direct sums with separate blocks at every site. Put
\[
 H(Z)=W(I)\log F_I(Z),\qquad H(0)=-\infty .
\]
Require that adjoining a one-dimensional factor at an unused site preserves
$H$, and that a common binary label $\sum_{b=0}^1\bigotimes_{i\in I}\ket b_i$
has value $W(I)$. Thus a wire of dimension $2^q$ between two sites has value
$q$ times their distance. Nonzero rescaling preserves $H$ by applying the
scalar and its inverse locally. Folding a direct sum onto a common format gives
\begin{equation}\label{eq:sum}
 2^{H(\sum_j Z_j)/W(I)}\le \sum_j 2^{H(Z_j)/W(I)}.
\end{equation}
Compatibility concerns $H$. The normalization $W(I)$ in \eqref{eq:sum}
must be chosen for the sites at which the sum is taken.

Let $Y_k=I_{2^{2k}}$ have rows at $A,B$ and columns at $A',B'$, respectively,
with $k$ qubits per site. Its two independent labels have alphabet size
$2^k$ and supports $\{A,A'\}$ and $\{B,B'\}$. Thus $H(Y_k)=4k$ and
$\fnorm{Y_k}=2^k$. Write $\mathcal P_{\rm loc}(X)=\sup_H H(X)$ over
compatible systems on the five sites. Let $h_2$ denote binary entropy,
with $0\log 0=0$.

\begin{hypothesis}[Stability of the crossing wires]\label{hyp:plane}
For any complex tensor $X$ of the same format as $Y_k$, put
$\alpha=\log(1+3\fnorm{Y_k-X}/2^k)$. If $\alpha<1$, then
\begin{equation}\label{eq:stability}
 (1-\alpha)\bigl(4k-\mathcal P_{\rm loc}(X)\bigr)
 \le \tfrac{14}{5}h_2(\alpha).
\end{equation}
\end{hypothesis}

\paragraph{Derivation from the planar approximation theorem.}
Take the modular flat of dimension two supplied by~\cite[Theorem 5.8]{ATG}.
Write $\mathcal P_2$ for the supremum of the ordinary complex values on
the whole plane. By the flat diagonal law~\cite[Theorem 4.2]{ATG}, every
such system restricts to a compatible system on our five sites. Hence
$\mathcal P_{\rm loc}(X)\ge\mathcal P_2(X)$. We require no extension in
the reverse direction.

Apply the final clause of~\cite[Theorem 8.1]{ATG} with $Y=Y_k$, $Z=X$,
$L=Y_k-X$ and $G=0$. This clause allows arbitrary complex $Z,L$ and
sets $\beta=0$. The only term on the right besides entropy is $\alpha K_L$, where
$K_L=\max\{0,\mathcal P_2(L)-4k\}$ for $L\ne0$ and $K_0=0$.
The geometric bound in that theorem, evaluated at the origin, gives
\[
 0\le K_L\le k\sum_{x\in S}\|x-O\|_2-4k=0 .
\]
All four corners are at unit distance from $O$. Thus the theorem gives
$(1-\alpha)(4k-\mathcal P_2(X))\le W(S)h_2(\alpha)$, and
\eqref{eq:stability} follows by the comparison of suprema above.

\section{An exponential lower bound for CCZ states}
\subsection{Partial swaps and compressed Bell labels}\label{sec:sector}
The construction uses a binary code twice. Its distance suppresses the nonidentity
swaps. Its dimension controls how many bits can be saved on a third register.

\paragraph{Choice of code.}
Fix a sufficiently large $k$, put $r=\lfloor k/16\rfloor$, and choose a subspace
$D\le\F^k$ of dimension $r$ with minimum distance at least $k/4$.
Indeed, for a uniformly random linear map $\F^r\to\F^k$, a union bound over
nonzero inputs gives failure probability at most
\[
  (2^r-1)\,2^{-k(1-h_2(1/4))}<1,
 \qquad h_2(p)=-p\log p-(1-p)\log(1-p).
\]
Here we used the entropy bound for the volume of a binary Hamming ball.
Avoiding all low-weight images also ensures injectivity.

For $d\in D$, let $S_d$ swap the two $k$-qubit registers at precisely the
positions in the support of $d$. For $a=(x,y)\in\F^{2k}$ define the real Bell vector
\begin{equation}\label{eq:bell}
 B_a=2^{-k/2}\sum_{b\in\F^k}(-1)^{b\cdot y}\ket{b,b+x}.
\end{equation}
Different $x$ give disjoint supports, and orthogonality at fixed $x$ follows
from Fourier orthogonality. Writing $*$ for coordinatewise multiplication,
the change of variable $b\mapsto b+d*x$ gives
$S_d B_a=(-1)^{d\cdot(x*y)}B_a$.

\begin{lemma}[Sector identity]\label{lem:sector}
There are a character $\sigma:D\to\{\pm1\}$ and a nonempty label set
$\cS$ of size at most $2^{2k-r}$ such that the matrix $U$ with columns
$B_a$ for $a\in\cS$ and zero otherwise satisfies
\begin{equation}\label{eq:identity}
 \norm U_{\op}=1,\qquad
 Y_k=2^r UU^\transpose-\sum_{d\in D\setminus\{0\}}\sigma(d)S_d.
\end{equation}
\end{lemma}
\begin{proof}
Every character occurs among the Bell vectors. Take $x$ to be all ones
and extend the corresponding linear functional on $D$ to $y\cdot d$ on
$\F^k$. Choose a character with the fewest labels and take
$\cS=\{(x,y):(-1)^{d\cdot(x*y)}=\sigma(d)\text{ for all }d\in D\}$.
The $2^r$ sectors partition $2^{2k}$ labels, proving the size bound.
The nonzero columns of $U$ are orthonormal. The matrix
$2^{-r}\sum_{d\in D}\sigma(d)S_d$ is one on their span and zero on the
other Bell vectors, by character orthogonality. It therefore equals
$UU^\transpose$. Isolating $S_0$ proves the identity.
\end{proof}

\begin{lemma}[Label compression]\label{lem:hash}
Put $\ell=2k-r+1$ and $J=2k+1$. There are linear maps
$h_j:\F^{2k}\to\F^\ell$ and contractions $L_j:\C^{2^\ell}\to\C^{2^{2k}}$
such that, viewing the column index of $U$ as a third tensor factor,
\begin{equation}\label{eq:hash}
 V_j=\sum_{a\in\cS} B_a\otimes\ket{h_j(a)},\qquad
 U=\sum_{j=1}^J(\id\otimes L_j)V_j .
\end{equation}
\end{lemma}
\begin{proof}
A uniform linear map fails to isolate a fixed $a\in\cS$ with probability
at most $(|\cS|-1)2^{-\ell}<1/2$. For $J$ independent maps the probability
that some label is never isolated is at most $|\cS|2^{-J}<1$.
Assign each label to one map isolating it. Let $L_j$ send the assigned
singleton buckets to their original basis vectors and all other buckets
to zero. This partial isometry recovers each assigned vector once.
\end{proof}

\subsection{Reconstruction from a nearby vector}\label{sec:reconstruct}
We next turn an arbitrary approximation to $c_k$ into a matrix close to $Y_k$.
The norm estimates concern the entire approximating vector. In particular,
near-linear dependence among the stabilizers has no effect on them.

\begin{lemma}[Preparation]\label{lem:prep}
For each $j$ there is a contraction $M_j$ taking stabilizer states to scalar
multiples of stabilizer states or zero, with
\begin{equation}\label{eq:prepare}
 M_j c_k=2^{(r-3k)/2} V_j .
\end{equation}
\end{lemma}
\begin{proof}
Group the three registers of $c_k$ by type. Then
\[
 c_k=2^{-3k/2}\sum_{x,y,z\in\F^k}(-1)^{z\cdot(x*y)}\ket{x,y,z}.
\]
Project the third register against the unit vector
$\ket{D,\sigma}=2^{-r/2}\sum_{d\in D}\sigma(d)\ket d$.
This is a stabilizer state, since a linear encoding of $r$ plus states
prepares the uniform superposition on $D$ and Pauli $Z$ gates supply the
character. The resulting coefficient at $a=(x,y)$ is
\[
 2^{-(3k+r)/2}\sum_{d\in D}\sigma(d)(-1)^{d\cdot(x*y)}
     =2^{(r-3k)/2}\mathbf 1_{\cS}(a).
\]
Append $\ell$ zero qubits and use CNOTs to implement the isometry
$\ket a\mapsto\ket a\ket{h_j(a)}$. On the first two registers apply
Hadamards to $y$, add that register into $x$ by CNOTs, and exchange
the register order. This sends $\ket{x,y}$ to $B_a$ from~\eqref{eq:bell}.
The hash is still present, so the only normalization factor is the one
computed in the projection. All operations after it are isometries.
Projection against a stabilizer bra is a Clifford change of basis followed by
computational postselection, which preserves stabilizer rays or gives zero.
\end{proof}

Let $f$ be a sum of $R$ scaled stabilizers with
$\norm{f-c_k}_2\le\eps_k$, where $\eps_k=o(2^{-k}/k)$. Set
\[
 \hV_j=2^{(3k-r)/2}M_j f,\qquad
 \hU=\sum_{j=1}^{J}(\id\otimes L_j)\hV_j .
\]
Each $\hV_j$ is a sum of at most $R$ scaled stabilizers on registers of
widths $(k,k,\ell)$. We make no such assertion about $\hU$, since the
decoders $L_j$ are arbitrary local linear maps. Lemmas~\ref{lem:hash}
and~\ref{lem:prep} give
\begin{equation}\label{eq:err}
 \fnorm{\hV_j-V_j}\le 2^{(3k-r)/2}\eps_k,\qquad
 \fnorm{\hU-U}\le e_k:=J2^{(3k-r)/2}\eps_k.
\end{equation}

\paragraph{Restoring the identity.}
Keep the nonidentity terms in~\eqref{eq:identity} exact and form
\begin{equation}\label{eq:X}
 X=2^r\hU\hU^\transpose-\sum_{d\in D\setminus\{0\}}\sigma(d)S_d .
\end{equation}
The transpose is ordinary, even when $f$ has complex coefficients. It
represents a bilinear contraction of the two label legs. With $E=\hU-U$,
\begin{align}
 \fnorm{X-Y_k}
 &=2^r\fnorm{EU^\transpose+UE^\transpose+EE^\transpose}\notag\\
 &\le 2^r(2e_k+e_k^2)
 =2J\,2^{(3k+r)/2}\eps_k+J^2 2^{3k}\eps_k^2. \label{eq:close}
\end{align}
Here $\norm U_{\op}=1$ and $\norm E_{\op}\le\fnorm E$.
Put $q_k=J2^k\eps_k=o(1)$, since $J=2k+1$. Dividing by $\fnorm{Y_k}=2^k$
gives
\[
 \frac{\fnorm{X-Y_k}}{2^k}\le 2q_k\,2^{-(k-r)/2}+q_k^2=o(1).
\]
Thus $\alpha_k=\log(1+3\fnorm{Y_k-X}/2^k)=o(1)$ uniformly in $f$.

\subsection{The spectral upper bound}\label{sec:upper}
Fix an arbitrary compatible system from Section~\ref{sec:plane}.
We first bound the values on the two triangles separately, and then use the
common center to contract the two copies.

\begin{lemma}[Three registers]\label{lem:cap}
On either triangle, place a stabilizer state $s$ with $k$ qubits at each
outer vertex and $\ell$ at $O$. Then
\[
 H(s)\le \tfrac35 k+\tfrac35 k+\tfrac25\ell
      =2k-\tfrac25(r-1).
\]
\end{lemma}
\begin{proof}
By the tripartite stabilizer normal form~\cite[Sections III and VI]{BFG},
local Cliffords transform $s$ into a tensor product of EPR pairs, GHZ triples
and local qubits. These invertible maps preserve $H$. Assign weight $3/5$
to each outer qubit and $2/5$ to each central qubit. An EPR pair costs the
distance between its sites, either $6/5$ or $1$, exactly the sum of its
two weights. A GHZ triple costs the triangle width $8/5$, the sum of its
three weights. Local qubits have value zero. Additivity gives the claim.
\end{proof}

Each decoded summand in $\hU$ is a local image of a scaled stabilizer on the
smaller registers. Using Lemma~\ref{lem:cap} before decoding, monotonicity
under $L_j$, and then~\eqref{eq:sum} for $JR$ terms on the triangle gives
\begin{equation}\label{eq:tri}
 H(\hU)\le 2k-\tfrac25(r-1)+\tfrac85\log(JR).
\end{equation}
This holds separately on $ABO$ and $A'B'O$. Extend both tensors to the five
sites by adjoining trivial factors, take their product, and apply the single
linear functional $\sum_a\bra a\otimes\bra a$ at $O$. Removing the resulting
trivial factor and using scalar invariance yields
\begin{equation}\label{eq:contract}
 H(2^r\hU\hU^\transpose)
 \le 4k-\tfrac45(r-1)+\tfrac{16}5\log(JR).
\end{equation}
This argument uses neither reflection symmetry of the system nor a
four-party stabilizer normal form.

For each swapped coordinate two wires of length $2$ become two wires
of length $8/5$ (Figure~\ref{fig:geometry}). Thus
$H(S_d)=4k-\tfrac45\wt(d)$. Apply~\eqref{eq:sum} to~\eqref{eq:X}
on the rectangle with width $14/5$. For every system,
\begin{align}
 2^{(H(X)-4k)/(14/5)}
 &\le 2^{[-4(r-1)+16\log(JR)]/14}
       +\sum_{d\in D\setminus\{0\}}2^{-2\wt(d)/7}\notag\\
 &\le 2^{[-4(r-1)+16\log(JR)]/14}+2^{-k/112}.
 \label{eq:upper}
\end{align}
Indeed $\wt(d)\ge k/4$ off zero, and $r-k/14\le-k/112$.

\begin{proof}[Proof of the CCZ bound in Theorem~\ref{thm:main}]
By~\eqref{eq:close}, $\alpha_k<1$ for large $k$. Hypothesis~\ref{hyp:plane}
gives $\mathcal P_{\rm loc}(X)\ge4k-o(1)$, since $h_2(\alpha_k)\to0$.
Taking the supremum in the pointwise estimate~\eqref{eq:upper} now yields
\[
 2^{-h_2(\alpha_k)/(1-\alpha_k)}
 \le 2^{(\mathcal P_{\rm loc}(X)-4k)/(14/5)}
 \le 2^{[-4(r-1)+16\log(JR)]/14}+2^{-k/112}.
\]
The left side tends to one, so the first term on the right is at least
$1/2$ for all sufficiently large $k$. Consequently
\[
 \log R\ge \frac{r-1}{4}-\log J-\frac78
          =\frac{k}{64}-O(\log k).
\]
Taking the minimum over approximations proves the first part of~\eqref{eq:rates}.
\end{proof}

\section{Transfer to powers of the \texorpdfstring{$T$}{T} state}\label{sec:transfer}

\begin{lemma}[Injection with Euclidean error]\label{lem:injection}
If a Clifford circuit with at most $m$ additional $T$ gates prepares
$\psi$ from stabilizer ancillas, returning any work qubits to zero,
then $\chi_\delta(\psi)\le\chi_\delta(t_m)$. In particular,
$\chi_\delta(t_m)$ is nondecreasing in $m$.
\end{lemma}
\begin{proof}
Inject one copy of $t_1$ per gate. Apply a CNOT from the data qubit to
the resource, measure the resource in the computational basis, and apply
$S=\operatorname{diag}(1,i)$ to the data on outcome one. The two corrected
maps on the data are $T/\sqrt2$ and $\zeta T/\sqrt2$, with
$T=\operatorname{diag}(1,\zeta)$. Measure unused copies in the same basis.
For the resulting branch maps $K_b$ on the resource register,
\[
 \sum_{b\in\F^m}K_b^\dagger K_b=I,\qquad
 K_b t_m=2^{-m/2}e^{i\theta_b}\psi\otimes\ket{0}^{\otimes w},
\]
where $w$ counts work qubits. If $\norm{v-t_m}_2\le\delta$, the sum of
the squared branch errors is at most $\delta^2$, so some branch has error
at most $2^{-m/2}\delta$. Rescale that branch by $2^{m/2}e^{-i\theta_b}$
and project the work qubits onto zero. Each stabilizer term gives at most
one stabilizer term. For monotonicity take $\psi=t_s$ for any $s\le m$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For bits $a,b,c$, the integer identity
\[
 4abc=a+b+c-(a\oplus b)-(a\oplus c)-(b\oplus c)+(a\oplus b\oplus c)
\]
implements $\CCZ$ with seven $T$ gates. Compute the parities with CNOTs,
apply the indicated phases using $T^\dagger=S^\dagger T$, and uncompute.
Take $k=\lfloor m/7\rfloor$ and let $\eps_k=\max_{0\le s\le6}\delta_{7k+s}$.
Since $m2^{m/7}\delta_m\to0$, we have $k2^k\eps_k\to0$.
Lemma~\ref{lem:injection} and monotonicity in the tolerance give
\[
 \chi_{\delta_m}(t_m)\ge\chi_{\delta_m}(c_k)\ge\chi_{\eps_k}(c_k).
\]
Since $k/m\to1/7$, the rate is at least $1/(7\cdot64)$.
\end{proof}

\paragraph{A bound at every length.}
There is an absolute $c>0$ with $\chi_{2^{-2m}}(t_m)\ge 2^{cm}$ for
every $m\ge1$. To handle the finite prefix, observe that the one-qubit
marginal of a stabilizer is maximally mixed or a Pauli eigenstate.
Indeed, each one-qubit Pauli expectation is $0$ or $\pm1$, and at most
one of the three can be nonzero. Projecting the first qubit onto $t_1$
therefore has success probability at most $(1+1/\sqrt2)/2$. The squared
distance from $t_m$ to any stabilizer line is at least
$(1-1/\sqrt2)/2>2^{-4m}$. Hence the rank is at least two at every
length, and decreasing $c$ covers the finite prefix.

\subsection{Fixed error using Liu's theorem}
The additional input is the first inequality of~\cite[Theorem 1(b)]{Liu},
with any fixed $\kappa>\ln2$. For each fixed $0\le\delta<1$ there is a constant
$A=A_{\delta,\kappa}>0$ such that for every $k\ge1$,
\begin{equation}\label{eq:liu}
 \chi_{\exp(-\kappa k)}(c_k)\le\chi_\delta(t_{3\lceil Ak\rceil}).
\end{equation}
For $k=\lfloor(m-3)/(3A)\rfloor$ we have $3\lceil Ak\rceil\le m$.
Since $\exp(-\kappa k)=o(2^{-k}/k)$, the CCZ estimate and
Lemma~\ref{lem:injection} give
\begin{equation}\label{eq:fixed}
 \liminf_{m\to\infty}\frac{\log\chi_\delta(t_m)}{m}
 \ \ge\ \frac{1}{192A}>0 .
\end{equation}
This proves the exponential assertion of Corollary~\ref{cor:fixed}.
The other assertion follows from the elementary argument below, independently
of~\eqref{eq:liu}.

\subsection{A fixed-error consequence using a 15-qubit code}\label{sec:rm}
We give a direct proof that any polynomial bound at fixed error $\delta<1/\sqrt2$
would contradict Theorem~\ref{thm:main}. The essential point is to suppress
general coherent errors while retaining control of two distinguished amplitudes.

\begin{lemma}\label{lem:rm}
For fixed $j\ge1$, $0\le\delta<1/\sqrt2$ and sufficiently large $n$ divisible
by $15^j$, there exists $\eta_n=O_{j,\delta}(n^{-j})$ with
$\chi_{\eta_n}(t_{n/15^j})\le2\chi_\delta(t_n)$.
\end{lemma}
\begin{proof}
Use the orthonormal basis $T_s=Z^s t_n$, $s\in\F^n$, with
$Z=\operatorname{diag}(1,-1)$ and $Z^s=\bigotimes_i Z^{s_i}$.
On a block of length $15$ let $G$ be the row span of the matrix with
the $15$ distinct nonzero four-bit columns. Put $U_0=G^\perp$,
$C=G+\langle\mathbf1\rangle$. Every nonzero element of $G$ has weight
eight. For one representative $x$ per coset of $C$, define
\[
 K_x=\frac14\sum_{b=0}^1\sum_{h\in G}
       i^{|x*(h+b\mathbf1)|}\ket b\bra{x+h+b\mathbf1}.
\]
This stabilizer map translates by $x$, applies $S$ gates on its support,
and decodes the coset by a linear change of basis and projections onto
zero and plus states. Since $\zeta^{|h+b\mathbf1|}=\zeta^{-b}$ and
$|x+y|=|x|+|y|-2|x*y|$ for binary addition, summing over $h$ gives
\[
 K_xT_s=2^{-5}\zeta^{|x|}(-1)^{s\cdot x}
 \mathbf1_{U_0}(s)\, Z^{|s|}\overline{t_1}.
\]
Thus $\sum_x K_x^\dagger K_x$ projects onto the span of $T_s$ with
$s\in U_0$. Indeed different parities have orthogonal outputs, and for
equal parities in $U_0$ the difference lies in $C^\perp$, so its signs
sum to zero over the $2^{10}$ cosets unless the labels coincide.

Randomly permute the $n$ positions and apply the block maps in parallel.
For $s\ne0,\mathbf1$ the probability of landing in $U_0^{n/15}$ is at most
$56/n^2$. By complementation take $w=|s|\le n/2$. Weight one is detected.
Otherwise expose $w-2$ positions. Of the remaining pairs at most seven
cancel the syndrome. The check columns are distinct, with seven pairs
for a prescribed nonzero sum in one block and at most one for a sum
across two blocks. Hence the probability is at most
$7/\binom{n-w+2}{2}\le56/n^2$.

Choose a sum $v_0$ of $R=\chi_\delta(t_n)$ scaled stabilizers with
$\norm{v_0-t_n}_2\le\delta$. Put $n_i=n/15^i$ and $Q_i=Z^{\otimes n_i}$.
At each stage use the orthogonal decomposition
\[
 v_i=a_it_{n_i}+b_iQ_it_{n_i}+\rho_i,\qquad
 \rho_i\perp\operatorname{span}\{t_{n_i},Q_it_{n_i}\}.
\]
This decomposition only defines the coefficients and residual.
The next stage takes the entire vector $v_i$ as input.

For $i<j$, put $p=n_i/15$. By the permutation bound and the projector
identity, some permutation $\pi$ satisfies
\[
 \sum_{\mathbf x}\norm{K_{\mathbf x}\pi\rho_i}_2^2
 \le \frac{56}{n_i^2}\norm{\rho_i}_2^2,\qquad
 K_{\mathbf x}=\bigotimes_{\nu=1}^p K_{x_\nu}.
\]
Indeed, on averaging over $\pi$, each squared basis coefficient of $\rho_i$
is weighted by its acceptance probability. Each of the $2^{10p}$ branches
maps $t_{n_i}$ to $\lambda_{\mathbf x}\overline{t_p}$ and $Q_it_{n_i}$
to $\pm\lambda_{\mathbf x}Q_{i+1}\overline{t_p}$, with
$|\lambda_{\mathbf x}|=2^{-5p}$. Choose a branch with squared residual
at most the average and set
\[
 v_{i+1}=\overline{\lambda_{\mathbf x}^{-1}K_{\mathbf x}\pi v_i}
 =\overline{a_i}t_p\pm\overline{b_i}Q_{i+1}t_p+u_i,\qquad
 \norm{u_i}_2\le\frac{\sqrt{56}}{n_i}\norm{\rho_i}_2 .
\]
The permutation, branch map, rescaling and complex conjugation each
preserve stabilizer rays or give zero. Thus every $v_i$ has at most $R$
terms. By orthogonality, $\norm{\rho_{i+1}}_2\le\norm{u_i}_2$, and each
of $|a_i|,|b_i|$ changes by at most $\norm{u_i}_2$ in this step. Hence
\[
 \norm{\rho_j}_2\le
 \delta\,56^{j/2}15^{j(j-1)/2}n^{-j},\qquad
 \sum_{i=0}^{j-1}\norm{u_i}_2=O_j(n^{-1}).
\]
Set $g_\delta=1-\sqrt2\,\delta>0$. Since $|a_0-1|^2+|b_0|^2\le\delta^2$,
we have $|a_j|-|b_j|\ge g_\delta-O_j(n^{-1})\ge g_\delta/2$ for large $n$.
Finally, with $a=a_j$, $b=b_j$, put $D=(aI-bQ_j)/(a^2-b^2)$.
Then $Dv_j=t_{n_j}+D\rho_j$ and
$\norm D_{\op}\le1/(|a|-|b|)\le2/g_\delta$. As $Q_j$ is a Pauli, $Dv_j$ has
at most $2R$ terms, and its error is at most
\[
 \eta_n=\frac{2\delta}{g_\delta}\,56^{j/2}15^{j(j-1)/2}n^{-j}.
 \qedhere
\]
\end{proof}

\begin{proof}[Completion of Corollary~\ref{cor:fixed}]
Fix $K>0$ and choose $0<c<1/448$. By Theorem~\ref{thm:main},
$\chi_{2^{-s}}(t_s)\ge2^{cs}$ eventually. Put
$s=\lceil(K\log m+1)/c\rceil$, fix an integer $j>K/c$, and take
$n=15^j\lfloor m/15^j\rfloor$. Then $n/15^j\ge s$ for large $m$ and
$\eta_n=O_{j,\delta}(n^{-j})\le2^{-s}$. Lemmas~\ref{lem:injection} and~\ref{lem:rm}
give
\[
 \chi_\delta(t_m)\ge\chi_\delta(t_n)\ge
 \tfrac12\chi_{\eta_n}(t_{n/15^j})
 \ge\tfrac12\chi_{2^{-s}}(t_s)\ge m^K .
\]
Since $K$ is arbitrary, this proves the remaining assertion.
\end{proof}

\appendix
\section{An alternative using the two-error estimate}\label{app:dyadic}
The main proof uses~\cite[Theorem 8.1]{ATG} over $\C$ with $G=0$.
Here we show how the weaker dyadic estimate
in~\cite[Theorem 1.1]{ATG} suffices even for arbitrary complex coefficients.

\begin{theorem}\label{thm:alternative}
The two-error inequality of~\cite[Theorem 1.1]{ATG} for the rectangle
of Section~\ref{sec:plane} suffices to deduce both rates in~\eqref{eq:rates}.
\end{theorem}

\begin{proof}
Each stabilizer ray has a representative with entries in $\{0,\pm1,\pm i\}$.
Indeed its support is an affine space, and the Pauli symmetries relating any
two supported entries give their ratio in $\{\pm1,\pm i\}$. In the expansions
of $\hV_j$, absorb the common scalars into the coefficients and approximate
these coefficients by Gaussian dyadics. For fixed $k$ the subsequent operations
are polynomial, so the resulting matrix $X'$ can satisfy
$\fnorm{X'-X}\le2^{-k}$. The maps $L_j$ and the swaps have integer entries.
Set $Z'=(X'+\overline{X'})/2$. It has real dyadic entries and
$\fnorm{Z'-Y_k}\le\fnorm{X'-Y_k}$. Both $X'$ and $\overline{X'}$ obey
\eqref{eq:upper}, since complex conjugation preserves the stabilizer class.
Thus the same upper bound holds for $Z'$ up to a factor two by~\eqref{eq:sum}.

Write $Y_k=Z'+G'+L'$ with $G'=0$ and choose a common denominator $2^b$
for $Z'$. In the two-error estimate, $G'$ is divisible by $2^q$ for every
positive integer $q$. Letting $q\to\infty$ at fixed $k$ makes $b/(b+q)$
vanish. The diameter is two and the full array has $2^{4k}$ entries, giving
\[
 4k-\mathcal P_{\rm loc}(Z')\le
 \frac{8k\alpha+(14/5)\log 3}{1-\alpha},
 \qquad
 \alpha=\log\bigl(1+3\fnorm{L'}/2^k\bigr)=o(1).
\]
Consequently the left side of~\eqref{eq:upper} for $Z'$ has supremum at
least $2^{-o(k)}$. The swap contribution decays exponentially, so
$\log R\ge k/64-o(k)$ follows again. Lemma~\ref{lem:injection} then gives
the second rate just as in Section~\ref{sec:transfer}.
\end{proof}

This argument uses no continuity of an individual spectral functional.
The order of the limits is important. We first choose the precision of
the rounded coefficients for a fixed approximation at a fixed length.
Only after this choice do we send $q$ to infinity. Thus no bound on
the size of the original coefficients or their denominators enters the
asymptotic estimate. Both routes through~\cite{ATG} rely on the same
underlying modular comparison theory.

\end{document}